\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Pentagons and cyclic five-cuts in a minimum counterexample to the Berge--Fulkerson conjecture},pdfauthor={Yiheng Fang}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\rel}{\mathcal R}
\newcommand{\states}{\mathcal B}
\newcommand{\supp}{\mathcal S}
\newcommand{\counts}{\mathcal C}
\newcommand{\lab}{\operatorname{lab}}
\newcommand{\st}{\operatorname{st}}
\newcommand{\sym}{\mathbin{\triangle}}
\newcommand{\fname}[1]{\texttt{\detokenize{#1}}}
\title{Pentagons and cyclic five-cuts in a minimum counterexample to the Berge--Fulkerson conjecture}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Suppose that \(G\) is a minimum-order counterexample to the Berge--Fulkerson conjecture on six perfect matchings covering every edge of a bridgeless cubic graph exactly twice. We prove that the pentagons of \(G\) are vertex-disjoint and that each meets at most one hexagon, in a single edge. After deleting a pentagon, its five outside neighbours are pairwise at distance at least three. At most one three-edge path joins any two of them in total, and it must join consecutive positions. For a cyclic five-cut with more than five vertices on each shore, we obtain a unique pair of boundary relations up to symmetry. The cut endpoints on either shore have mutual distances at least six, and each shore has at least 45 vertices. Cyclic five-cuts do not cross. Distinct nontrivial ones share at most one edge and have disjoint smaller shores of equal order. The computer-assisted proof bounds the boundary states that can be recovered by restoring one or two deleted paths.
\end{abstract}


\section{Introduction}

An \emph{exact six-cover} of a graph is a list of six perfect matchings in which each edge occurs exactly twice. Repeated matchings are allowed. The Berge--Fulkerson conjecture asserts that every bridgeless cubic graph has such a cover \cite[p.~193]{Fulkerson}. We work with finite multigraphs, counting a loop twice towards the degree and distinguishing parallel edges. A bridge is an edge whose deletion increases the number of components. A perfect matching meets every vertex exactly once. Repeating each class of a proper three-edge-colouring gives an exact six-cover.

A \emph{circuit} is a connected 2-regular subgraph. We call circuits of lengths five and six \emph{pentagons} and \emph{hexagons}, respectively. The two induced subgraphs defined by a vertex bipartition are the \emph{shores} of the cut consisting of all edges between them. A cut is \emph{cyclic} if each shore contains a circuit. We call a cyclic five-cut \emph{nontrivial} if both shores have more than five vertices. Two cuts \emph{cross} if all four intersections of their shores are nonempty. A circuit crosses a cut if it uses an edge of the cut.

M\'a\v{c}ajov\'a and Mazzuoccolo \cite[Theorem~1.2]{MM} proved that a minimum counterexample is a cyclically five-edge-connected snark. In particular, every cyclic cut has at least five edges. Cutting the edges of a cyclic five-cut leaves five terminals on each shore. A cover of the whole graph exists exactly when the two shores admit a common assignment of matching indices to these terminals. The set of assignments admitted by a shore, taken up to renaming the six indices, is its \emph{boundary relation}.

M\'a\v{c}ajov\'a, Mazzuoccolo and Tabarelli \cite[Proposition~4.4 and Appendix]{MMT} list thirteen candidate pairs of relations. In twelve cases a pentagon is one shore. Li \cite[Propositions~5.1 and~5.2]{Li} reduces these twelve to four. We recover the same four relations independently and determine the restrictions they impose on paths outside the pentagon. For nontrivial cuts our enumeration gives a complementary pair that differs from the printed Case~XIII. Section~\ref{sec:comparison} explains why the switch used in \cite[Proposition~4.1]{Li} to exclude the printed case leaves this pair open.

\begin{theorem}\label{thm:main}
Suppose that \(G\) has minimum order among all bridgeless cubic multigraphs without an exact six-cover. Then the following statements hold.
\begin{enumerate}
\item[(i)] \(G\) is simple and connected, has girth at least five and is cyclically five-edge-connected.
\item[(ii)] Let \(v_0,\ldots,v_4\) occur in this order on a pentagon \(P\), and let \(t_i\) be the neighbour of \(v_i\) outside \(P\). In \(G-V(P)\) the \(t_i\) have pairwise distances at least three. In total at most one unoriented simple path of length three joins two distinct \(t_i\), and its positions are consecutive. Up to dihedral renumbering, the boundary relation of \(G-V(P)\) and the additional restrictions on distances are as in Table~\ref{tab:classes}.
\item[(iii)] Distinct pentagons are vertex-disjoint. Each pentagon meets at most one hexagon, and any such intersection consists of one edge and its ends.
\item[(iv)] If \(G\) contains a pentagon, then \(|V(G)|\ge 30\).
\item[(v)] Every nontrivial cyclic five-cut has the complementary relations \(Y_{30},Y_{26}\) of~\eqref{eq:Y}, up to a common permutation of positions and exchange of shores. Within either shore the five cut endpoints have pairwise distances at least six. Each shore has at least 45 vertices, so \(|V(G)|\ge90\) in this case. Every circuit crossing the cut has length at least 14.
\item[(vi)] No two cyclic five-cuts cross. Distinct nontrivial ones share at most one edge. If there are at least two nontrivial ones, each has a unique smaller shore. These smaller shores are pairwise disjoint, have equal orders and have equal relations up to permutations of the terminals.
\end{enumerate}
\end{theorem}

The order bound in (iv) comes from an enumeration confined to the neighbourhood of a pentagon and its possible completions. The census in \cite[Corollary~8.5]{BGHM} already gives order at least 38. A more recent computation of Petersen colourings \cite[Observation~10]{Petersen} gives the following stronger consequence, proved in Section~\ref{sec:order}.

\begin{corollary}\label{cor:external}
Under the hypotheses of Theorem~\ref{thm:main}, \(G\) has at least 40 vertices. In particular at least 35 vertices lie outside any pentagon.
\end{corollary}

The key step in Section~\ref{sec:paths} is to bound a relation from above after deleting a prescribed path. Every way of restoring the path to an attainable boundary must return a state in the original relation. This gives simultaneous restrictions on the larger boundary left by deletion. For two short paths we can restore either one first. In the case of disjoint paths the resulting bound is 34 states, whereas the presence of just one such path already forces at least 37.

\section{Boundary states and path switches}\label{sec:states}

Use \(D=\{0,\ldots,5\}\) as the set of matching indices, also called colours. An edge label is a two-element subset of \(D\). In a labelling the three labels incident with each vertex must partition \(D\). Taking the edges bearing each index as a matching proves the equivalence with exact six-covers.

Cutting edges produces a fragment with numbered dangling edges, called terminals. We also allow a free edge having two terminal ends and no vertex. Its ends carry the same label. We write \(\rel(F)\) for the boundary relation of a fragment \(F\), using the same notation for a shore with its cut edges left as terminals.

For \(n\) terminals numbered from zero, a word \(w\) of \(n\) labels has six columns \(a_i=\{j:i\in w_j\}\). Each position occurs twice. Each column of an attainable word satisfies
\[
                        |a_i|\equiv n\pmod 2 .
\]
Indeed, counting uses at vertices gives the parity of the number of vertices, which is \(n\bmod 2\) by the degree sum. A free edge contributes two terminal uses of each of its colours. Encode a set of positions by the sum of \(2^j\) over its elements. The \emph{state} \(\st(w)\) is the list of the six columns sorted as integers. Write \(\states_n\) for the set of these lists subject only to the incidence and parity conditions. For a state \(s\), the word \(\lab(s)\) gives at each position the two slots containing it.

Two words have the same state exactly when a colour permutation takes one to the other, since equal columns may be matched with multiplicity. Thus \(\rel(F)\subseteq\states_n\) consists of the states of words extending to \(F\). Two fragments glue along corresponding terminals precisely when their relations intersect. In fact one can rename the colours on one fragment to match the given word on the other.

To generate \(\states_n\), start with six zero columns. At position \(j\) add \(2^j\) to each of two distinct slots in all possible ways, sort and remove duplicates. Impose parity after the final step. Every choice at the next position is available from any representative of a partial word. This gives
\[
\begin{array}{c|rrrrrr}
 n&4&5&6&7&8&9\\ \hline
 |\states_n|&10&56&701&8421&119610&1718536 .
\end{array}
\]

\subsection{Switches and support}

Fix distinct colours with columns \(a,b\). Edges bearing exactly one of these colours have degree zero or two at each vertex. Their open paths pair the positions of \(a\sym b\), including a free edge as a path when appropriate. For a pairing \(p\) put
\[
 O(a,b,p)=\{(a\sym U,b\sym U): U\text{ is a union of blocks of }p\}.
\]
Exchanging the colours on the selected paths gives the indicated columns and preserves the pairing. For disjoint colour pairs the switches are independent. Even on an edge used by two paths, a switch on one colour pair leaves membership of the other colours unchanged.

\begin{lemma}\label{lem:support}
For an attainable state and any collection of disjoint pairs of colour slots, one can choose one pairing for each pair so that the entire product of the corresponding sets \(O\), with untouched columns retained and each result sorted, lies in the relation.
\end{lemma}
\begin{proof}
Choose one extension and use its actual path pairings. Perform all indicated switches on that extension.
\end{proof}

For \(T\subseteq\states_n\), let \(\supp(T)\) be the result of repeatedly deleting states that fail Lemma~\ref{lem:support} for some single slot pair with \(T\) as the current relation. Any actual relation contained in the input survives throughout, by induction. More generally, every subset satisfying the test survives, so the final set is independent of the order of deletions. To generate pairings, match the least remaining position to each other one in turn and recurse, with one empty pairing on the empty set. Complementary block selections only exchange the two columns, so one fixed block may be omitted. For \(|a\sym b|\le2\) the test is automatic.

\subsection{Counting extensions}\label{sec:count}

For a fixed fragment count extensions of a \emph{specified labelled word} with the actual path pairings prescribed on up to \(h\) disjoint pairs of slots. Represent such a count by the sorted unmarked columns and a sorted list of marked triples \((a,b,p)\). In each triple replace the two columns by the lexicographically least sorted pair in \(O(a,b,p)\).

\begin{lemma}\label{lem:counts}
The count is well defined by these data. For any two unmarked slots with columns \(a,b\), the variable \(v\) for the current data satisfies
\begin{equation}\label{eq:count}
                       v=\sum_{p}v_p ,
\end{equation}
where \(p\) runs through the pairings of \(a\sym b\), and \(v_p\) marks this pair with \(p\) and removes the two slots from the unmarked list. Equal summands occur with their multiplicities.
\end{lemma}
\begin{proof}
The normalization of a triple acts by bijections on extensions, since each switch is an involution preserving all marked pairings. Permuting slots also gives a bijection. Thus there is no orbit-size factor. The extensions partition according to their actual pairing on the selected slots, proving~\eqref{eq:count}. Normalizing a previous mark preserves the paths for these two slots. A permutation carries the choice of slots along with it, including when some columns are equal. Hence one equation for each available pair of column values suffices.
\end{proof}

Generate the equations of Lemma~\ref{lem:counts} recursively from all states, using \(|a\sym b|\ge4\) and stopping at \(h\) marks. Store each equation once as a parent and a sorted list of children. At \(n=7\) the depth-one system has \(175371\) variables and \(85092\) equations. The depth-two system has \(831516\) variables and \(762972\) equations.

For a proposed upper bound \(T\) set unmarked variables outside \(T\) to zero. The reduction \(\counts_h(T)\) returns the unmarked states whose counts have not been forced to zero by the following operations.
\begin{enumerate}
\item Substitute all identifications and remove zero summands. A zero parent forces every child to zero. If the parent occurs on the right, cancel one copy and set the remaining terms to zero.
\item Identify a parent with zero for an empty sum and with its child for a singleton sum. Identify parents of identical sums.
\item For each parent with at most 40 distinct remaining sums, compare two sums at a time, cancelling their common multiset. If one side becomes empty, set all terms on the other side to zero. If both sides become singletons, identify the two variables.
\item Remove identities and duplicate equations. Repeat to stability.
\end{enumerate}
All steps follow from equality and nonnegativity. The size cutoff merely omits comparisons. Thus \(\counts_h(T)\) contains every actual relation contained in \(T\). The computational details in Appendix~\ref{app:checks} specify the reduction order and a further elimination step used on five terminals.

\section{Small cuts and five-terminal relations}\label{sec:small}

For the rest of the paper fix a graph \(G\) as in Theorem~\ref{thm:main}. The empty graph has a cover and covers of components combine index by index. Hence \(G\) is nonempty and connected. A loop would make the remaining edge at its vertex a bridge. For later use, a nonempty induced forest with \(c\) components and \(b\) outgoing edges has order
\begin{equation}\label{eq:forest}
                              b-2c
\end{equation}
by the cubic degree sum.

\subsection{Replacement fragments}

Assume there is a cyclic cut of size at most five and choose one of minimum size \(k\). Each shore is connected, since a circuit component of a disconnected shore would give a smaller cyclic cut. Bridgelessness gives \(k\ge2\). If \(k=2\), close each shore by joining its terminals. Every bridge within a shore separates the two terminals, for otherwise it would be a bridge of \(G\). The new edge bypasses all such bridges and itself lies on a circuit. The two smaller closures have covers by minimality. On each shore the two terminal labels coincide, and renaming colours aligns the labels. This contradicts the choice of \(G\).

If \(k\ge3\), a shore bridge would split the shore into parts receiving \(r,k-r\) cut edges, both positive. A part receiving just one would have boundary two, hence would contain a circuit by~\eqref{eq:forest}, contradicting minimality of \(k\). Thus each part receives at least two cut edges and has boundary at most \(k-1\). Both parts must be forests, impossible since the shore contains a circuit. Consequently the shores are bridgeless. Each has at least \(k\) vertices by the degree sum and the presence of a circuit. If \(k=3\), close each shore by a vertex joined to all three terminals. These smaller graphs are bridgeless and the partitions of \(D\) at the new vertices can be aligned. This excludes \(k=3\).

For \(k=4,5\) replace the opposite shore by any of the following fragments, called caps, in every terminal order.
\begin{enumerate}
\item Join two terminals directly. Join the other two directly for \(k=4\), or attach the other three to one vertex for \(k=5\).
\item Use a path on \(k-2\) vertices, with two terminals at each end and one at each interior vertex.
\item For \(k=5\), when the replaced shore has more than five vertices, use a pentagon.
\end{enumerate}
Each replacement reduces the order. The retained shore is bridgeless. A direct join has an alternative path in that shore, and each attached cap component has at least two attachments. Deleting any internal path edge leaves attachments on both sides, and a pentagon has no bridge. Thus minimality forces the retained relation to meet every applicable cap relation.

In the first cap equality on the chosen pair suffices by parity. For the path cap let the end pairs of labels be \(a,b\) and \(c,d\). Each pair must be disjoint. The complements of \(a\cup b\) and \(c\cup d\) are the incident path labels. Hence for \(k=4\) the unions must agree, and for \(k=5\) their intersection must equal the middle terminal label. These tests are also sufficient. The first two constructions together give 6 distinct cap relations for \(k=4\) and 25 for \(k=5\).

\subsection{Enumerating disjoint relations}\label{sec:enumerate}

We give the search explicitly since it is used for both values of \(k\). For each state \(s\) and each partition of the six slots into three pairs, generate one implication for a proposed relation \(X\),
\begin{equation}\label{eq:support}
 s\in X\quad\Longrightarrow\quad
 \text{there exists }T\in\mathcal T\text{ with }T\subseteq X .
\end{equation}
For each choice of three path pairings, form the product in Lemma~\ref{lem:support} and remove \(s\) from its set of resulting states. These sets are the alternatives \(\mathcal T\). Discard rules with an empty alternative and remove duplicate rules, then discard proper supersets of other alternatives within a rule. The numbers of rules for four and five terminals are 22 and 350.

Maintain separate required and forbidden sets for each shore. A required state is forbidden on the other shore. A state may be absent from both. For each unmet cap, reject if no available member remains and require the member if it is unique. In~\eqref{eq:support} discard alternatives meeting the forbidden set. If none remain, forbid \(s\). If \(s\) is required, require every member of the intersection of the remaining alternatives. Repeat until stable, rejecting conflicts.

For an unmet cap branch on its first present available member, forbidding all earlier choices in that branch. For an unsatisfied rule with required antecedent one may use the same branching on a list containing one undecided state from each surviving alternative. At least one listed member must occur. Otherwise branch on an undecided state as present or absent. Record fully decided assignments. Each inference is necessary and the branches exhaust the possibilities. The same procedure applies to one shore with a prescribed forbidden set.

\begin{proposition}\label{prop:small}
The graph \(G\) satisfies Theorem~\ref{thm:main}(i). Both shores of every cyclic five-cut are connected and bridgeless.
\end{proposition}
\begin{proof}
With the six four-terminal caps the two-shore search returns no pair. This proves the cyclic connectivity bound. Consequently every cyclic five-cut is minimum when one exists, so the shore arguments above apply.

A triple of parallel edges gives a colourable component. A digon with two outgoing edges has a cyclic complement by~\eqref{eq:forest}, which is impossible. A triangle must have a forest as complement, necessarily one vertex, giving \(K_4\), coloured by opposite edges. A quadrilateral has no chord by triangle exclusion and must leave a forest of two adjacent vertices. Each attaches to an opposite pair, again by triangle exclusion. The result is \(K_{3,3}\), coloured by adding the part indices modulo three. All these colourable cases contradict the absence of an exact six-cover.
\end{proof}

\subsection{The five positions}

Identify the positions with \(\mathbb Z/5\mathbb Z\), writing \(ij\) for the unordered pair \(\{i,j\}\). Put
\[
 K=\binom{\mathbb Z/5\mathbb Z}{2},\qquad
 A=\{01,12,23,34,04\},\qquad B=K\setminus A .
\]
For \(U,V\subseteq K\) let \(U\odot V\) consist of unordered pairs with one entry from each set, allowing repetitions. The six odd column sizes sum to ten. There is one state \(*\) with a full column and five singletons. Every other state has two triples and four singletons. The pairs missing from the triples determine the state, since the singleton multiplicities fill the remaining incidences. Thus \(\states_5=\{*\}\cup(K\odot K)\).

A pentagon in order \(A\) has relation
\begin{equation}\label{eq:pent}
                         \{*\}\cup(A\odot A).
\end{equation}
Indeed, for a triple the two uncovered vertices must be adjacent. For a singleton the remaining four vertices form a path with a perfect matching, and the full column needs no rim edge. These individual matchings suffice. The multiplicities of consecutive rim edges sum to four at every vertex, so odd length forces every multiplicity to be two.

\begin{proposition}\label{prop:class}
For a nontrivial cyclic five-cut the two relations, up to common renumbering and shore exchange, are
\begin{equation}\label{eq:Y}
 Y_{30}=(A\odot A)\cup(B\odot B),\qquad
 Y_{26}=\{*\}\cup(A\odot B).
\end{equation}
For a pentagon \(P\) the relation of \(G-V(P)\), up to a dihedral permutation, is one of
\begin{equation}\label{eq:X}
                 X_s=B\odot(K\setminus F)
\end{equation}
with \(s=|X_s|\) and \(F\) as in Table~\ref{tab:classes}.
\end{proposition}

\begin{proof}
For a nontrivial cut require the 25 small caps and the 12 pentagon orders on each shore. For efficiency first assign each of the ten repeated missing-pair states to neither shore, the first or the second. Among these \(3^{10}\) assignments take representatives under the 120 position permutations, and expand the outputs by the same permutations. This preserves the families of caps and rules. The search of Section~\ref{sec:enumerate} gives 12 ordered pairs. To check equality with~\eqref{eq:Y}, pair each pentagon order with its complementary order in \(K\). Take the union of their relations minus the star on one shore and its complement in \(\states_5\) on the other. The six unordered pairs so obtained, in both orders, give exactly the output.

For a pentagon the outside neighbours are distinct by girth. Its complement therefore contains at least five vertices and is cyclic by~\eqref{eq:forest}. With the 16 states in~\eqref{eq:pent} forbidden and the 25 small caps required, the one-shore search gives 71 subsets of \(X_{40}=B\odot K\).

For each subset set the other unmarked counts to zero in~\eqref{eq:count} at depth two. There are 851 variables and 820 equations. Use the identifications of Section~\ref{sec:count} without comparing sums by cancellation. At each fixed point apply integer row elimination as specified in Appendix~\ref{app:checks}. A row with all nonzero coefficients of the same sign forces all its terms to zero. A row with two opposite coefficients of equal magnitude identifies its variables. Iterate and reject the subset if any count required to be positive vanishes. Since the elimination may expose different consequences in different numberings, require survival in all ten dihedral numberings. Table~\ref{tab:search} gives the totals. To compare the final sets with~\eqref{eq:X}, test both orders of the two missing pairs for each nonstar state. The first must lie in \(B\) and the second outside \(F\) in at least one order. The dihedral images of the four sets give exactly the 16 outputs.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Candidate relations opposite a fixed pentagon. The last column requires every dihedral image to pass the count test.}\label{tab:search}
\begin{tabular}{r r r r}
\hline
Size & Support and caps & Integer rows & All numberings\\ \hline
25&5&0&0\\
28&5&2&0\\
32&15&5&5\\
33&20&0&0\\
34&5&2&0\\
36&5&0&0\\
37&5&5&5\\
38&5&0&0\\
39&5&5&5\\
40&1&1&1\\ \hline
Total&71&20&16\\ \hline
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Relations \(X_s\) opposite a pentagon in the numbering of~\eqref{eq:X}. The third column lists the possible positions of the unique three-edge path if one exists. The last column gives additional lower bounds in \(G-V(P)\).}\label{tab:classes}
\begin{tabular}{r l l l}
\hline
\(s\)&\(F\)&Three-edge path&Distance at least five\\ \hline
40&\(\varnothing\)&any consecutive pair&---\\
39&\(\{24\}\)&none&---\\
37&\(\{03,13\}\)&\(01\)&\(04,12\)\\
32&\(\{13,23,24\}\)&none&\(01,04\)\\ \hline
\end{tabular}
\end{table}

The two sets in~\eqref{eq:Y} partition all 56 states. The dihedral orbits in Table~\ref{tab:classes} have sizes \(1,5,5,5\), respectively. We prove the distance assertions next and return to the comparison with earlier classifications in Section~\ref{sec:comparison}.

\section{Paths outside a pentagon}\label{sec:paths}

\subsection{Deleting and restoring a path}

Consider a five-terminal shore with distinct terminal vertices \(t_i\). Delete the vertices of a path of length \(d\) from \(t_i\) to \(t_j\) with no terminal vertex in its interior. Each deleted vertex leaves one leg besides the two edges used by the path extended through its end terminals. The new boundary has \(d+4\) positions. Read the other three terminals in increasing order and then the \(d+1\) legs from \(t_i\) to \(t_j\). An extra edge between two deleted vertices becomes a free edge with two terminal ends.

For a word \(L\) of leg labels form \(H(L)\) as follows. Start with each of the fifteen possible labels \(x\) and set \(q=x\). For each successive \(b\) in \(L\), abandon this \(x\) if \(q\cap b\ne\varnothing\), and otherwise set
\[
                            q=D\setminus(q\cup b).
\]
On success put \((x,q)\) in \(H(L)\). The partition condition forces exactly this recurrence. For a residual word \(w\) let \(\pi_{ij,d}(w)\) be the set of five-states obtained by inserting the two labels from each member of \(H(L)\) at \(i,j\), keeping the other three labels. This set depends only on the state of \(w\). We also write \(\pi_{ij,d}(s)\) for its value on \(\lab(s)\).

\begin{lemma}\label{lem:restore}
Suppose the original relation is contained in \(X\). Start with
\[
 T_0=\{s\in\states_{d+4}:\pi_{ij,d}(s)\subseteq X\}
\]
and let \(T\) result from applying \(\supp\) or \(\counts_h\) to \(T_0\). Then the residual relation is contained in \(T\), and the original relation is contained in
\[
                      Z=\bigcup_{s\in T}\pi_{ij,d}(s).
\]
\end{lemma}
\begin{proof}
Every restoration of an attainable residual word extends its labelling over the deleted path. Free edges retain their labels. Hence all these restorations belong to \(X\), so the residual state lies in \(T_0\), even if it admits no restoration. The reductions preserve every attainable state. Conversely, restricting any original labelling gives an attainable residual word, and the original labelling supplies one of its restorations.
\end{proof}

\subsection{One path}

Apply Lemma~\ref{lem:restore} to the shore opposite \(P\). Table~\ref{tab:paths} gives the complete single-path calculations for this shore. In each row generate \(\states_{d+4}\), use the recurrence for \(H\) to test inclusion in \(X_s\), apply the indicated reduction and accumulate the union \(Z\) by the same recurrence. In particular the input includes all empty projections.

\begin{table}[htbp]
\centering
\caption{Restoration in the complement of a pentagon. Each row uses \(X_s\) as an upper bound.}\label{tab:paths}
\begin{tabular}{r c r c r r r}
\hline
\(s\)&\(ij\)&\(d\)&Reduction&\(|T_0|\)&\(|T|\)&\(|Z|\)\\ \hline
40&02&1&\(\counts_2\)&30&0&0\\
40&02&2&\(\counts_1\)&558&157&22\\
40&01&2&\(\counts_2\)&554&216&37\\
40&02&3&\(\counts_1\)&7605&6203&28\\
37&04&3&\(\supp\)&7565&4335&18\\
37&23&3&\(\supp\)&7579&5934&31\\
32&01&3&\(\supp\)&7273&4591&24\\
32&23&3&\(\supp\)&7335&5588&15\\
32&12&3&\(\counts_2\)&7325&5919&29\\
39&01&3&\(\counts_2\)&7632&4594&27\\
39&04&3&\(\counts_2\)&7638&6132&37\\
39&23&3&\(\counts_2\)&7638&5919&29\\
40&01&3&\(\counts_2\)&7654&6141&40\\ \hline
32&01&4&\(\supp\)&112718&100944&24\\
32&23&4&\(\supp\)&112548&104821&32\\
37&04&4&\(\supp\)&114345&98137&18\\ \hline
\end{tabular}
\end{table}

\begin{lemma}\label{lem:short}
The \(t_i\) have mutual distances at least three in \(G-V(P)\). Each path of length three between distinct \(t_i\) obeys the position restrictions in Table~\ref{tab:classes}. The additional distance bounds there also hold.
\end{lemma}
\begin{proof}
All four relations lie in \(X_{40}\) and each has size at least 32. Hence when using \(X_{40}\) a projection of size less than 32 is impossible. Consecutive positions at distance one give a quadrilateral. The first two rows of Table~\ref{tab:paths} exclude distance one and then distance two at nonconsecutive positions.

Consider a path \(t_0,u,t_1\) of length two. Together with \(P\) and the two attachments it forms two pentagons sharing \(v_0v_1\). These eight vertices have six legs, in the order
\[
                     v_2,v_3,v_4,\quad t_0,u,t_1 .
\]
There are no extra edges within either triple by girth. An edge between the triples would identify one of \(t_2,t_3,t_4\) with \(t_0,u,t_1\), contrary to distinctness or the distance-one exclusion. The graph remaining after removing the eight vertices is connected. Indeed, each cyclic component needs at least five outgoing edges and each tree component at least three. A disconnected remainder could only be two singleton trees. A singleton would have two neighbours in one triple, at distance at most two along that triple, contradicting girth.

Cap these six legs by a path on four vertices. For labels \(a,b,c,d,e,f\) in the displayed order, place \(a,b\) at the first end, \(c,f\) at the successive interior vertices and \(d,e\) at the last end. Any bridge of the remainder has attachments on both sides by bridgelessness of \(G\), so the connected cap bypasses it. Both sides of any cap edge have attachments to the connected remainder, and deleting any one attachment leaves five others. The resulting smaller bridgeless cubic graph has a cover. Propagating the two end complements one step into the cap requires
\begin{equation}\label{eq:cap}
 a\cap b=d\cap e=\varnothing,\qquad c\subseteq a\cup b,\qquad
 f\subseteq d\cup e .
\end{equation}
The six-terminal remainder is precisely the residual fragment of the third row of Table~\ref{tab:paths}. Testing~\eqref{eq:cap} on \(\lab(s)\) for its 216 surviving states gives zero successes. This contradicts minimality.

It follows that any path of length three or four under consideration has no internal terminal vertex, since such a vertex would split it into two paths of length at least three. The fourth row excludes nonconsecutive positions at length three. For \(s<40\) compare \(|Z|\) with the actual size \(s\). For \(s=37,39\) the reflection \(i\mapsto1-i\) preserves \(F\) and interchanges \(04,12\) and \(23,34\). For \(s=32\) the reflection \(i\mapsto-i\) interchanges \(01,04\) and \(12,34\), fixing \(23\). The length-three rows thus leave only \(01\) for \(X_{37}\) and no pair for \(X_{39}\) or \(X_{32}\). The length-four rows exclude \(01,04\) for \(X_{32}\) and \(04,12\) for \(X_{37}\). The calculation for \(X_{32}\) at \(23\) retains all 32 projections.
\end{proof}

Let \(R\) denote the entire set of 6141 residual states in the row \(s=40,ij=01,d=3\). Any three-edge path between terminal vertices can be brought to this ordered pair by a dihedral permutation. Regardless of the original class, its residual relation then lies in \(R\). By Lemma~\ref{lem:short} the presence of the path also implies
\begin{equation}\label{eq:threshold}
                         |\rel(G-V(P))|\ge37 .
\end{equation}

\subsection{Restoring two paths in either order}\label{sec:joint}

\begin{proposition}\label{prop:joint}
In \(G-V(P)\) there is at most one three-edge path in total between distinct terminal vertices.
\end{proposition}
\begin{proof}
Every internal vertex of such a path is adjacent to its nearer terminal and to no other terminal, by Lemma~\ref{lem:short}. Thus paths with disjoint end pairs are disjoint. With one common end they can share just that end or also the first edge there. Two distinct paths with the same ends cannot have a common internal vertex, since the two alternatives at the other end would form a quadrilateral. Sharing both internal vertices would give the same path.

By the position restrictions the end pairs are edges of the pentagon order. For incident pairs move the common position to \(0\), and for disjoint pairs move the unused position to \(4\). The latter leaves a four-vertex path in the pentagon order with a unique perfect matching. The four configurations are therefore
\begin{enumerate}
\item two paths at \(01\),
\item paths at \(01,04\) with a common first edge,
\item paths at \(01,04\) sharing only \(t_0\),
\item paths at \(01,23\).
\end{enumerate}

Delete the union of the two paths. The following triples specify the three incidences at every removed vertex. A digit denotes an original terminal, a capital letter denotes an edge appearing twice in its row, and a lower-case letter denotes a residual leg. Assign \(r,s,t\), as far as needed, to the untouched terminals in the last column in the given order.
\[
\begin{array}{c@{\quad}l@{\quad}c}
1&\mathtt{0HJ\ HaK\ KbL\ L1M\ JcN\ NdM}&234\\
2&\mathtt{0tH\ HJK\ JaL\ Lb1\ KcM\ Md4}&23\\
3&\mathtt{0HJ\ HaK\ KbL\ Lc1\ JdM\ MeN\ Nf4}&23\\
4&\mathtt{0aH\ HbK\ KcL\ Ld1\ 2eJ\ JfM\ MgN\ Nh3}&4
\end{array}
\]
For each residual word perform the following two tests. For \(k=1,2\), require
\[
               \st(w_k)\in R\qquad\text{for every }(x,y)\in H(L_k).
\]
Juxtaposition denotes a sequence of labels. The arguments of \(H\) and the words are
\begin{equation}\label{eq:joint}
\begin{array}{c|cc|cc}
 &L_1&w_1&L_2&w_2\\ \hline
1&cd&rstxaby&ab&rstxcdy\\
2&cd&rsytxab&ab&srytxcd\\
3&def&rsyxabc&abc&sryxdef\\
4&efgh&xyrabcd&abcd&rxyefgh
\end{array}
\end{equation}
In the first test restore the vertices of the second path outside the first. The first path is still absent. In the second test reverse these roles. In case 1 the restored segment consists of the two internal vertices. In case 2 it runs from just beyond the common neighbour through the terminal vertex on that arm. In case 3 it starts just beyond \(t_0\), and in case 4 it is the entire other path. The triple lists give \(L_k\) in traversal order. The first three entries of \(w_k\) are the untouched terminals in the numbering that takes the still absent path to \(01\). The first test uses order \(01234\) throughout. The second uses \(01234,04321,04321,23401\), respectively. The other four entries give the legs of that absent path.

An additional edge inside the removed set pairs two residual legs. Their labels agree in an actual word. Restoring one end preserves the label at the other end, and restoring both yields one edge with the prescribed label. Hence every choice in the indicated \(H(L_k)\) extends an attainable residual labelling to the corresponding single-path fragment. We may include words without these extra equalities in the search because the two tests are applied separately to each word and never change its leg labels.

Generate all states for each row and let \(T_0\) consist of those passing both tests. Set \(T=\supp(T_0)\). For each state in \(T\) use its label word in~\eqref{eq:joint} and accumulate
\[
        Z=\bigcup_{s\in T}\ \bigcup_{(x,y)\in H(L_1(s))}
                   \pi_{01,3}\bigl(w_1(s,x,y)\bigr).
\]
Restriction of an original labelling followed by the two restorations shows that \(Z\) contains the original relation. The complete counts are
\[
\begin{array}{c|r|rrr}
 \text{Case}&n& |T_0|&|T|&|Z|\\ \hline
 1&7&4011&1276&0\\
 2&7&3573&156&0\\
 3&8&83638&20113&15\\
 4&9&1496802&1330659&34
\end{array}
\]
Every last entry is less than 37, contradicting~\eqref{eq:threshold}.
\end{proof}

\begin{corollary}\label{cor:circuits}
The pentagons of \(G\) are vertex-disjoint. Each meets at most one hexagon, along precisely one edge with its ends.
\end{corollary}
\begin{proof}
A different circuit meeting \(P\) shares an edge with \(P\) by cubicity. Since \(P\) is chordless, the circuit also makes an excursion outside \(P\). Such an excursion uses two attachments and at least three edges between distinct terminal vertices. Hence the circuit has length at least six. Equality forces just one shared edge and one excursion with a three-edge path. This path determines the whole hexagon, and Proposition~\ref{prop:joint} allows at most one.
\end{proof}

\section{Nontrivial cyclic five-cuts}\label{sec:nontrivial}

\begin{proposition}\label{prop:separation}
In each shore of a nontrivial cyclic five-cut the five cut endpoints are pairwise at distance at least six. Each shore has at least 45 vertices, and every circuit crossing the cut has length at least 14.
\end{proposition}
\begin{proof}
Each shore is connected and bridgeless by Proposition~\ref{prop:small}, so every vertex has internal degree at least two. In particular the five endpoints are distinct. The maps \(j\mapsto a+bj\) modulo five, with \(b\ne0\), preserve or interchange \(A,B\). Both relations in~\eqref{eq:Y} are invariant under these maps, and any ordered pair of distinct positions can be mapped to \(01\).

If two endpoints have distance at most five, choose a shortest path among all pairs of endpoints. No endpoint occurs in its interior. Apply Lemma~\ref{lem:restore} with \(ij=01\) and \(\supp\) on each shore. The counts for the two relations are displayed side by side. The last two columns agree for the two computations.
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{|T_0|}&\multicolumn{2}{c}{\text{Each relation}}\\
 d&Y_{30}&Y_{26}&|T|&|Z|\\ \hline
 1&19&14&0&0\\
 2&453&444&34&0\\
 3&7046&6990&3927&0\\
 4&111166&111035&93748&0\\
 5&1668807&1667836&1590942&0
\end{array}
\]
Every projection union is empty, contradicting Proposition~\ref{prop:class}. A crossing circuit uses at least two cut edges and a segment between different endpoints in each shore. Its length is therefore at least \(2+6+6=14\).

In one shore take the five balls of radius two about the endpoints. Each root has two neighbours, each with two further neighbours in the shore. Girth ensures that these seven vertices are distinct. Separation ensures that the balls are disjoint with no edges between them. The only possible edge in a ball beyond its six tree edges joins grandchildren in different branches, creating a pentagon through the root. Corollary~\ref{cor:circuits} permits at most one such edge per ball. Thus at least six of the eight incidences left at the grandchildren lead outside the ball. The 35 vertices in the balls send at least 30 edges to further vertices of the shore, of which there must be at least ten.
\end{proof}

\subsection{Noncrossing}

\begin{lemma}\label{lem:cross}
No two cyclic five-cuts of \(G\) cross.
\end{lemma}
\begin{proof}
A cyclic shore of order five is a pentagon by girth and the degree sum. Two such pentagons are disjoint if distinct. A pentagon cannot cross a nontrivial five-cut by Proposition~\ref{prop:separation}. This deals with every cut having a five-vertex shore.

Suppose two nontrivial cuts \(C,C'\) cross. In the two shores of \(C\) let \(p,q\) count the internal edges belonging to \(C'\). Both numbers are at least two since each connected bridgeless shore splits into two nonempty parts. As \(p+q\le5\), assume \(p=2\).

In any shore split by just two internal edges choose the part meeting fewer endpoints of \(C\), say \(r\le2\). Its boundary has size \(2+r\le4\) and its complement contains a circuit. Hence the part is a forest of order at most \(r\) by~\eqref{eq:forest}. It contains \(r\) distinct endpoints, so equality holds and the part is a tree with \(r\ge1\). If \(r=2\), two endpoints are adjacent, contradicting Proposition~\ref{prop:separation}. The part is therefore a singleton endpoint.

If \(q=2\), each shore splits off a singleton. When the singletons lie on the same side of \(C'\), the number of edges of \(C\) in \(C'\) is zero if they are joined and two otherwise. On opposite sides the corresponding numbers are five and three. None equals \(5-p-q=1\).

If \(q=3\), the two cuts share no edges. On the side of \(C'\) containing the singleton, the part of the second shore contains exactly one endpoint of \(C\), namely the one joined to the singleton. Its boundary has size four and its complement contains the entire first shore of \(C\). Hence it is a forest. Adding the singleton by one edge leaves a forest, contradicting cyclicity of \(C'\).
\end{proof}

\subsection{Disjoint shores and common edges}

\begin{lemma}\label{lem:outer}
For any two distinct nontrivial cyclic five-cuts there are disjoint shores \(L,R\), one of each cut. They are the unique smaller shores of the respective cuts, and they agree in order and in boundary relation up to permutation.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cross} some choice of shores is disjoint. In particular, for nested defining sets one takes the inner set and the complement of the outer one. The middle set \(M=V(G)\setminus(L\cup R)\) is nonempty since the cuts differ.

If the relations of \(L,R\) have different sizes, align the numberings in~\eqref{eq:Y} and join them directly by five edges. Both pieces are connected and bridgeless and any attachment has four alternatives. The new graph is smaller, and its two relations are disjoint, contradicting minimality. The relations must therefore agree up to permutation.

If their orders differ, replace the larger shore in \(G\) by a fresh copy of the smaller shore, aligning the equal relations. The retained complementary shore still has a disjoint relation. The same bridgelessness argument gives a smaller counterexample. Thus \(|L|=|R|\), and since \(M\ne\varnothing\) both orders are strictly less than \(|V(G)|/2\).
\end{proof}

Applying Lemma~\ref{lem:outer} to every pair proves the assertions concerning the family of smaller shores. The uniqueness in the lemma ensures that all pairwise choices agree.

\begin{proposition}\label{prop:edges}
Distinct nontrivial cyclic five-cuts share at most one edge.
\end{proposition}
\begin{proof}
Use \(L,R,M\) as in Lemma~\ref{lem:outer}. The \(k\) common edges are precisely those joining \(L\) to \(R\). The boundary of \(M\) has size \(10-2k\). If \(k\ge3\), then \(M\) is a forest since its complement contains a circuit. By~\eqref{eq:forest}, \(0<|M|\le8-2k\). Only \(k=3\) remains. There are then two distinct endpoints in \(M\) of edges from \(L\). This forces a two-vertex tree, contradicting their separation in the shore complementary to \(L\).

Suppose \(k=2\). Write \(Y\) for the common relation of \(L,R\). Using the affine symmetry of~\eqref{eq:Y} independently on the two shores, place the common edges in the same order at positions \(0,1\). Read the six terminals of \(M\) first in the order \(2,3,4\) of \(L\) and then in that of \(R\).

For each \(s\in\states_6\), write \(\lab(s)=(u_0,\ldots,u_5)\). Form \(E(s)\) by trying all \(15^2\) ordered pairs of labels \(a,b\), allowing equality. Include the pair of states of
\[
                 (a,b,u_0,u_1,u_2),\qquad (a,b,u_3,u_4,u_5)
\]
whenever all columns of both words have odd size. If \(s\) is attainable in \(M\) and \(E(s)\) meets \(Y\times Y\), then we may rename colours independently on \(L,R\) to match the two words. This gives a cover of \(G\). Hence, even if \(M\) is disconnected, its relation is contained in
\[
 T_0=\{s\in\states_6:E(s)\cap(Y\times Y)=\varnothing\}.
\]
Computing \(E(s)\) for all 701 states and applying the single-pair reduction gives
\[
\begin{array}{c|rrr}
Y&|T_0|&|\supp(T_0)|&
 |\{s\in\supp(T_0):E(s)\ne\varnothing\}|\\ \hline
Y_{30}&154&34&0\\
Y_{26}&158&34&0
\end{array}
\]
The shore complementary to \(L\) has a nonempty relation by Proposition~\ref{prop:class}. Restrict a labelling of it to \(M\), renaming colours to give \(\lab(s)\). Its labels on the two shared edges give \(a,b\) above. The first word has odd columns by parity on the entire complementary shore, and the second by parity on \(R\). Thus \(E(s)\ne\varnothing\), contradicting the last column.
\end{proof}

\section{Order bounds}\label{sec:order}

\subsection{An enumeration around a pentagon}

\begin{proposition}\label{prop:order}
If \(G\) contains a pentagon \(P\), then at least 25 vertices lie outside \(P\).
\end{proposition}
\begin{proof}
Let \(U\) consist of the two neighbours of each \(t_i\) other than \(v_i\). Lemma~\ref{lem:short} gives ten distinct vertices, in five groups of two. Girth excludes an edge within a group. Each edge between groups gives a distinct three-edge path between terminal vertices. Hence \(m=|E(G[U])|\) is at most one, and any such edge joins consecutive groups. The remaining set \(W\) has order \(w=|V(G)|-20\). It receives \(20-2m\) edges from \(U\), so
\[
                        |E(G[W])|=(3w-20+2m)/2 .
\]
The graph order is even. Below 30, nonnegativity leaves only \((w,m)=(6,1),(8,0),(8,1)\). Accordingly \(G[W]\) has zero, two or three edges and is a forest. Distributing these edges among trees of maximum degree three gives the seven rows of Table~\ref{tab:order}, with isolated vertices understood.

Number \(v_i,t_i\) by \(i,5+i\), and the corresponding group in \(U\) by \(10+2i,11+2i\). For \(m=1\) take the extra edge to have ends 10 and 12 by symmetry. Use local numbers \(0,\ldots,w-1\) on \(W\). The ten rows describing edges from \(U\) to \(W\) are the sets of neighbours in \(W\) in order of their vertices in \(U\). Compare these sets by the integers \(\sum_{j\in S}2^j\).

Start with all fixed edges and let \(L\) be the group of permutations of \(W\) preserving the chosen forest. At row \(i=0,\ldots,9\), put \(u=10+i\) and try each subset \(S\) of \(W\) of size \(3-\deg(u)\) in the current graph, with the following restrictions.
\begin{enumerate}
\item Every member of \(S\) must have degree less than three and distance greater than three from \(u\), allowing infinite distance. If \(|S|=2\), the two members must be nonadjacent and have no common neighbour.
\item If \(i\) is odd and the preceding row has the same cardinality, require the current integer to be at least that of the preceding row.
\item Require \(S\) to have least integer among its images under the current \(L\).
\end{enumerate}
Insert the edges from \(u\) to \(S\), recurse with the setwise stabilizer of \(S\) in \(L\), and undo the insertion. At ten rows test the completed graph.

The first restriction excludes short circuits using one or two new edges. The degree and capacity counts force cubicity at completion. To see that the symmetry restrictions preserve a representative, choose a lexicographically least list of row integers under the forest permutations and exchanges of equal-size rows within each group. Such exchanges preserve the fixed edges, since groups incident with the extra edge have unequal row sizes. The current \(L\) preserves all earlier rows. Either symmetry rejection would therefore contradict leastness.

List circuits of lengths five and six by starting at their least vertex and extending through unused larger vertices. Record a return to the start when the first neighbour is smaller than the last. Keep graphs with disjoint pentagons and at most one hexagon meeting each pentagon, requiring exactly two common vertices in that event. This is necessary by Corollary~\ref{cor:circuits}. For each survivor sort edges by smaller and then larger endpoint. Recursively try every colour from a set of three unused at both ends of the next edge, undoing the choice on return. Success means reaching the end of the list. This exhausts all proper three-edge-colourings.

\begin{table}[htbp]
\centering
\caption{Completions of the pentagon neighbourhood. Counts refer to generated lists. The last column counts survivors without a proper three-edge-colouring.}\label{tab:order}
\begin{tabular}{r r l r r r r}
\hline
Order&\(m\)&Edges in \(W\)&Initial \(|L|\)&Completed&Survivors&Failures\\ \hline
26&1&none&720&1332&442&0\\
28&0&\(01,23\)&192&700393&170392&0\\
28&0&\(01,12\)&240&345622&112366&0\\
28&1&\(01,23,45\)&96&489638&47790&0\\
28&1&\(01,12,34\)&24&981396&119503&0\\
28&1&\(01,12,23\)&48&312196&39217&0\\
28&1&\(01,12,13\)&144&31652&12541&0\\ \hline
\end{tabular}
\end{table}

The last column of Table~\ref{tab:order} shows that all survivors admit exact six-covers by doubling their colour classes. This excludes every remaining order below 30 with a pentagon.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:small} and~\ref{prop:class} give the connectivity and boundary assertions. Lemma~\ref{lem:short}, Proposition~\ref{prop:joint} and Corollary~\ref{cor:circuits} give (ii) and (iii), and Proposition~\ref{prop:order} gives (iv). Proposition~\ref{prop:separation} completes (v). Lemmas~\ref{lem:cross} and~\ref{lem:outer} together with Proposition~\ref{prop:edges} prove (vi).
\end{proof}

\subsection{The bound from Petersen colourings}

\begin{proof}[Proof of Corollary~\ref{cor:external}]
A Petersen colouring maps the edges of a cubic graph to the edges of the Petersen graph, taking the three edges at each vertex bijectively to the three at some Petersen vertex. Each perfect matching of the Petersen graph therefore pulls back to a perfect matching.

Write the Petersen edges as \(a_i a_{i+1}, b_i b_{i+2}, a_i b_i\), with subscripts modulo five. Take all spokes as one perfect matching. For each \(i\) take the matching consisting of the spoke \(a_i b_i\) and the four edges
\[
 a_{i+1}a_{i+2},\quad a_{i+3}a_{i+4},\quad
 b_{i+1}b_{i+3},\quad b_{i+2}b_{i+4}.
\]
Each spoke occurs twice. Each rim has ten uses, distributed equally by rotation. Thus these six matchings form an exact six-cover and so do their preimages under any Petersen colouring.

Consequently \(G\) admits no Petersen colouring. By Proposition~\ref{prop:small} it is simple, so the lower bound of 40 from the computation of Goedgebeur et al.~\cite[pp.~11--12, Observation~10]{Petersen} applies. Subtracting five gives the assertion about the opposite shore.
\end{proof}

This corollary uses the external census of Petersen colourings. The enumeration in Proposition~\ref{prop:order} uses only the local restrictions proved here.

\section{Comparison with the five-cut classifications}\label{sec:comparison}

For this section use the one-based positions of M\'a\v{c}ajov\'a, Mazzuoccolo and Tabarelli \cite[Figures~6--7 and Appendix]{MMT}. Write
\[
 A'=\{12,23,34,45,15\},\qquad B'=\{13,14,24,25,35\},
 \qquad K'=A'\cup B'.
\]
Their \((12345)\) is the star, \((ij)(kl)\) denotes the two missing pairs, and \([ij]\) repeats \(ij\). In the latter type two identical triple columns leave two singleton columns at each of the missing positions.

\subsection{The pentagon cases}

In Cases I--XII the right relation is \(\{*\}\cup(A'\odot A')\). Table~\ref{tab:comparison} encodes the left relation by
\[
                    \bigl(B'\odot(K'\setminus C)\bigr)\setminus E .
\]
A string \(ijkl\) in \(E\) denotes \((ij)(kl)\). To read off \(C\), remove a cycle pair when all five of its pairings with diagonals are absent. The remaining omissions among pairs of diagonals form \(E\). Applying \(i\mapsto a\pm(i-1)\bmod 5\), \(0\le a<5\), to these left relations gives twelve disjoint orbits. Their union agrees state for state with the 71 candidates in Table~\ref{tab:search}.

\begin{table}[htbp]
\centering
\caption{Pentagon cases of \cite{MMT}. The last two columns count distinct dihedral images of the left relation and states of that relation admitting a surviving route assignment, respectively.}\label{tab:comparison}
\small
\begin{tabular}{l l l r r r}
\hline
Case&\(C\)&\(E\)&Size&Images&Surviving states\\ \hline
I&34,45&1414 1424 1435 2424 2435&25&5&24\\
II&34,45&1435 2435&28&5&24\\
III&45&1435 2424 3535&32&10&24\\
IV&45&1414 1435 3535&32&5&32\\
V&45&1435 3535&33&10&32\\
VI&45&1435 2424&33&10&24\\
VII&45&1435&34&5&32\\
VIII&---&1414 1424 2424 3535&36&5&24\\
IX&---&1414 1424 2424&37&5&37\\
X&---&2424 3535&38&5&32\\
XI&---&3535&39&5&39\\
XII&---&---&40&1&40\\ \hline
\end{tabular}
\end{table}

The survivors IV, IX, XI and XII of \cite[Propositions~5.1 and~5.2]{Li} are respectively \(X_{32},X_{37},X_{39},X_{40}\). For IV use \(i\mapsto i-2\bmod5\), taking \(14,35,45\) to \(24,13,23\). For the others use \(i\mapsto i-1\bmod5\), taking \(14,24\) in IX to \(03,13\) and \(35\) in XI to \(24\). The within-diagonal omissions in each case are all unordered pairs, with repetitions, of the excluded diagonals. This accounts for both possible orders of the entries in~\eqref{eq:X}.

\subsection{The printed Case XIII}

Put \(U=\{35,45,24,13,14\}\) and \(V=\{12,15,23,25,34\}\). The five nonstar rows of the right list on page~22 of \cite{MMT} have common pairs \(35,45,24,13,14\), respectively, with partners \(12,15,23,25,34\) in each row. The left list consists of two triangular arrays of row lengths \(5,4,3,2,1\). Their entries are all repeated or distinct pairs from \(U\) and from \(A'\), respectively. Thus the printed sets are
\[
 R^*=\{*\}\cup(U\odot V),\qquad
 L^*=(U\odot U)\cup(A'\odot A').
\]
In particular the second and ninth rows on the left both end in \([45]\), giving 29 distinct entries. Its intersection with \(R^*\) consists of the four pairs of \(45\) with \(A'\setminus\{45\}\). Figure~7 of \cite{MMT} instead has black cliques with loops on \(U,V\), giving 30 black types. The grey cross pairs still use \(U,V\).

Even the right set alone cannot be taken to \(Y_{26}\) by permuting positions. The cross pairs determine the two parts of a connected complete bipartite graph uniquely up to exchange. As an edge set on five positions, \(V\) has degree multiset \(1,2,2,2,3\), whereas both \(A'\) and \(B'\) are 2-regular. Interchanging the two vertex labels \(25\) and \(45\) in Figure~7 would yield~\eqref{eq:Y}. This interchange cannot arise from a permutation of the five terminals.

The distinction affects the switch in \cite[Proposition~4.1]{Li}. Take the full column of the star and the singleton at position 2. Their difference is \(\{1,3,4,5\}\). Switching one path gives one of
\[
                    (13)(45),\qquad (14)(35),\qquad (15)(34).
\]
Each has both entries in the same part of \(U,V\), so all three are absent from \(R^*\). However, \((13)(45)\in Y_{26}\) in one-based notation, since \(13\in B'\) and \(45\in A'\). Thus the obstruction to the printed right set does not exclude~\eqref{eq:Y}. Li explicitly conditions the deduction of \cite[Theorem~1.1]{Li} on exhaustiveness of the printed classification. Whether every cyclic five-cut isolates a pentagon remains open in our analysis.

\subsection{Simultaneous path pairings}

We also tested~\eqref{eq:Y} by the route condition of \cite[Definition~3.1]{Li}. For a labelled boundary, a route assignment chooses a pairing of the column difference for every one of the fifteen colour pairs. For a proposed relation, generate all such assignments, initially retaining those for which switching any single block gives a state in the relation. In each round, for every such switch require a retained assignment at the resulting word agreeing on the switched pair and all colour pairs disjoint from it. Delete failures simultaneously to stability. An actual extension supplies an assignment surviving each round by the switch invariance in Section~\ref{sec:states}.

It suffices to keep all assignments on one sorted representative per state. After a switch sort stably and transport the required slot pairs by the sorting permutation. The test respects all renamings, including permutations of tied slots, by induction on the rounds. For labelled totals weight each representative by \(6!/\prod_c m_c!\), where \(m_c\) is the multiplicity of column \(c\).

An actual relation must retain an assignment at every state. The last column of Table~\ref{tab:comparison} therefore gives another derivation of the four pentagon classes. For the printed \(L^*,R^*\) of XIII only 10 and 12 states, respectively, retain assignments. For \(Y_{30}\) and \(Y_{26}\) the labelled totals are 11700 and 11520. Each labelled word in either relation has exactly one initial assignment and none is deleted.

\section{Discussion}\label{sec:discussion}

The separation estimate reduces the study of a nontrivial cyclic five-cut to shores of order at least 45 with specified, complementary relations. An immediate question is whether either relation in~\eqref{eq:Y} can be excluded for such a shore. The uniqueness of the route assignment for each labelled word gives a constraint on any proposed realization. The assignment by itself supplies no extension to a cubic fragment.

For a pentagon, the four relations in Table~\ref{tab:classes} remain possible under the tests used here. The computation at \(23\) for \(X_{32}\) illustrates the limit of the method. All 32 projections survive at length four, which gives neither a distance-five bound nor a realization of that path. Excluding the nontrivial cuts and the four pentagon cases would still leave graphs of girth at least six without cyclic five-cuts. The general Berge--Fulkerson conjecture remains unresolved.

\appendix
\section{Reproducing the finite calculations}\label{app:checks}

The accompanying directory \fname{verify} contains the programs and three deletion certificates. The following commands run independently from the project directory with Python 3.13, assertions enabled, and \fname{g++} supporting C++17. They require only the standard libraries and the supplied files.
\begin{verbatim}
python -B verify/check_main.py
python -B verify/check_paths.py
python -B verify/check_joint.py
python -B verify/check_order.py
python -B verify/check_cuts.py
python -B verify/check_comparison.py
python -B verify/audit_a_check.py
\end{verbatim}

\subsection{Equations and searches}

The program \fname{check_main.py} constructs the caps, product rules and both two-shore searches, and reproduces Tables~\ref{tab:search} and~\ref{tab:classes} for the boundary classification. Number the unmarked states first in lexicographic order of their sorted integer columns. Number further variables on first visit in depth-first generation of~\eqref{eq:count}, taking unmarked value pairs in increasing order and pairings in the recursion order of Section~\ref{sec:states}. For identifications keep the larger number, with zero numbered last. A zero parent or a parent occurring among the children is processed before the other rules. In \fname{count.cpp} equal right sides are grouped after a sweep. After cancelling common terms between two sums one needs only the empty-side and two-singleton tests. Iterate until no identifications change. All discarded equations have become identities or are enforced by the identifications.

For the additional five-terminal elimination in Table~\ref{tab:search}, write the remaining equations as integer rows, parent minus sum, in order of parent and sorted child list. Use the following procedure at each fixed point of the identifications.
\begin{verbatim}
For each row r in order
    While r is nonzero and its greatest column a has a pivot u
        replace r by u[a] r - r[a] u
    If r is nonzero, save it as pivot at its greatest column
Visit the saved pivots in increasing order of pivot column
    Eliminate smaller pivot columns by the same integer operation
    If all nonzero entries have one sign, set their variables to zero
    If two entries are the only nonzero entries and sum to zero,
        identify their variables
\end{verbatim}
Repeat identifications and elimination until stable. Each row is an integer linear combination of valid equations, so every deduction holds for the actual nonnegative counts.

The program \fname{check_paths.py} verifies the rows through length three in Table~\ref{tab:paths}, the cap test~\eqref{eq:cap} and cases 1 and 2 of~\eqref{eq:joint}. It uses \fname{count.cpp} for the seven-terminal count systems. The program \fname{check_joint.py} constructs \(R\) afresh and verifies cases 3 and 4. The remaining rows of Table~\ref{tab:paths} and the calculations in Section~\ref{sec:nontrivial} are in \fname{check_cuts.py}. Both programs use \fname{large.cpp} for eight or nine terminals. Each state key consists of all six sorted columns, most significant first, in nine-bit fields. Equality compares the complete key.

The program \fname{check_order.py} uses \fname{order.cpp} for the seven forests of Table~\ref{tab:order}. The file \fname{xiii.txt} transcribes the two blocks of \cite[p.~22]{MMT} in printed order with brackets expanded. The program \fname{check_comparison.py} checks the two triangular arrays, the right list and the overlap, compares all 71 relations and runs the route test of Section~\ref{sec:comparison}.

As a separate check, \fname{audit_a_check.py} counts the state orbits by Burnside's lemma. For each permutation of the six colours it permits only fixed two-subsets at each position and tracks the six parities by toggling the corresponding bits. It generates cap relations using individual matchings and repeats the membership searches with separate branching on single states. It also checks the shared-edge calculation, the six-terminal cap and the Petersen cover. Its comparison of the two restoration orders with direct vertex partitions uses 1024 sampled words per configuration. The bounds in Proposition~\ref{prop:joint} use the exhaustive calculations above.

\subsection{Nine-terminal certificates}

Appending \fname{--full} to the commands for \fname{check_joint.py} and \fname{check_cuts.py} runs the exhaustive deletions to stability. With \fname{--generate} the programs also write the records. The default runs recompute the input sets, verify the recorded deletions in order and recompute all surviving projections.

For the certificate indexing, generate words depth first, trying the fifteen labels in increasing numerical order of their six-bit masks. For columns tied on the prefix, require their next bits in nondecreasing order. This takes one representative of each orbit, since the prefix stabilizer permutes tied columns freely. The last label is forced by parity and must have size two. In case 4 of~\eqref{eq:joint} use position order \(a,b,c,d,e,f,g,h,r\). For the two single paths use positions \(2,3,4\) followed by the six path legs. Number the words passing the initial universal tests consecutively from zero in generation order. Keep the original numbers through all deletions and sort the columns as integers before referring to slots.

\begin{center}
\begin{tabular}{l l r r r r}
\hline
File&Calculation&Initial&Records&Remaining&\(|Z|\)\\ \hline
\fname{joint.bin}&Case 4&1496802&166143&1330659&34\\
\fname{y30.bin}&\(Y_{30},\ d=5\)&1668807&77865&1590942&0\\
\fname{y26.bin}&\(Y_{26},\ d=5\)&1667836&76894&1590942&0\\ \hline
\end{tabular}
\end{center}

Each record consists of four unsigned bytes \(b_0,b_1,b_2,b_3\). The state index and slot pair are
\[
 b_0+256b_1+65536b_2,\qquad
 (i,j)=(\lfloor b_3/6\rfloor,b_3\bmod 6).
\]
Require a state in range and still present, with \(0\le j<i<6\). For every pairing of the difference of columns \(i,j\), verify that at least one union of its blocks gives a sorted state outside the current set. Only then delete the indicated state. In the pairing recursion one may abandon a branch as soon as a union of already chosen blocks fails, since that union remains available in every completion. The last block may be omitted by complementary selection. The difference has even size at most eight, so at most eight unions are needed for a fixed pairing.

Induction using Lemma~\ref{lem:support} shows that every attainable state survives the records. The upper bound from the final union needs no assumption of saturation, since retaining additional states can only enlarge that union.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}